\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.89in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathptmx,tgtermes}
\usepackage{microtype,xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Joint spectra of multiple averages at rounded affine times},pdfauthor={Mark Gladden - Astra 6.3},
 pdfsubject={Hausdorff dimension, symbolic dynamics and multiple ergodic averages}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\numberwithin{equation}{section}
\newcommand{\A}{\mathcal A}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\dim_{\mathrm H}}
\newcommand{\HB}{\overline{\dim}_{\mathrm B}}
\newcommand{\LB}{\underline{\dim}_{\mathrm B}}
\newcommand{\BB}{\dim_{\mathrm B}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\fr}[1]{\{#1\}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\hd}{d_{\mathrm{Haus}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\Var}{Var}
\definecolor{deep}{HTML}{193B55}
\definecolor{teal}{HTML}{006D6B}
\definecolor{brick}{HTML}{AA4929}
\title{Joint spectra of multiple averages\\at rounded affine times}
\author{Mark Gladden - Astra 6.3\\\small\href{https://eqp.ai}{EQP.ai} research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A multiple average can sample adjacent digits, distant digits and the same digit several times. On a full shift over a finite alphabet we characterize the joint limits of ordinary Ces\`aro averages at positions $\lfloor ri+b\rfloor$ with positive real slopes and real offsets. We optimize expected scores and conditional entropies with weights $1/i$. The resulting compact convex sets converge. At each feasible vector, the maximum entropy divided by the logarithm of the metric base gives the Hausdorff dimension. For that vector we construct one measure realizing all its targets with the maximum entropy as a lower bound on local information per digit. This includes boundary values and countable families of tests. We obtain formulas for shifts of finite type, greedy $\beta$-expansions and coded images for nonlinear expanding interval systems. For closed sets admitting individual replacement by zero, we characterize equality of Hausdorff and upper box dimensions when minimal forbidden patterns have bounded size and bounded incidence per site. For finitely many rounded affine rules admitting that replacement, equality holds precisely when these patterns have uniformly bounded diameter.
\end{abstract}

\section{Overlapping observations}\label{s:intro}
Suppose we prescribe both frequency tables for the binary triples
\[
                 (x_i,x_{i+1},x_{2i})\qquad\text{and}\qquad(x_i,x_{2i},x_{3i}).
\]
Which prescriptions are consistent, and how much of the sequence can still be chosen freely? The first two entries of the first triple connect neighboring positions. Its first and last entries straddle a cut at $n$ for every $n/2<i\le n$. Thus joining two long words at $n$ can change a positive fraction of the observations up to $n$. Even selecting words optimally at each length leaves a problem of consistency between lengths.

We give an entropy formula in which an observation at time $i$ and the new information at position $i$ both receive weight $1/i$. The limits we prescribe are ordinary averages. The weights enter only in the optimization. To explain their role, suppose a finite group of sites has the form $t,2t,3t$. At length $n$ only the groups with $t\le n/3$ contribute the third digit, but those with $t\le n/2$ contribute the second. The reciprocal weights $1,1/2,1/3$ record these different frequencies of appearance. Harmonic averaging also allows a \emph{single} distribution of the group to be used at all three cutoffs. The proof first constructs approximate groups with this property, then passes to one infinite sequence law without assuming that successive groupings agree.

\subsection{The variational formula}
Let $\N=\{1,2,\ldots\}$, let $\A$ be an alphabet of size $m\ge2$, and put $\Sigma=\A^\N$. Give $\Sigma$ the metric $d_\kappa(x,y)=\kappa^{-\ell(x,y)}$, where $\ell$ is common prefix length and $\kappa>1$. We use $\kappa=m$ unless otherwise specified. Write $[x_1\ldots x_n]$ for a cylinder, $\sigma$ for the left shift, and $X_i$ for the coordinate maps. All logarithms and entropies are in nats.

A cylinder observation is a family of functions
\begin{equation}\label{eq:row}
 F_i(x)=\phi(x_{s_1(i)},\ldots,x_{s_l(i)}),\qquad
 s_j(i)=\floor{r_j i+b_j},\quad r_j>0,\quad b_j\in\R .
\end{equation}
Here $\phi$ is a fixed real function, and the ordered tuple of sites at $i$ is called a row. Repetitions are allowed. Use any fixed padding at nonpositive positions. A finite initial segment of observations may be set to zero before forming any of the quantities below. A \emph{test} is a uniform limit, over $i$ and $x$, of cylinder observations. This includes continuous functions of finitely many tails $\sigma^{s_j(i)-1}x$ at positive positions, by approximation on the compact product. A new list of sites is allowed for each test and each approximant.

For a finite vector $F$ of tests define
\[
 E_F(u)=\left\{x\in\Sigma:\ \lim_{n\to\infty}\frac1n\sum_{i=1}^n F_i(x)=u\right\},
 \qquad L_N=\sum_{i=1}^N\frac1i .
\]
Let $K_N(F)$ consist of all $(u,h)$ such that, for one probability $\nu$ on $\Sigma$,
\begin{equation}\label{eq:body}
 u=\frac1{L_N}\sum_{i\le N}\frac{\E_\nu F_i}{i},\qquad
 0\le h\le\frac1{L_N}\sum_{i\le N}\frac{H_\nu(X_i\mid X_{<i})}{i}.
\end{equation}
No invariance is required. For cylinder observations this is a finite problem, involving the first $N$ sites \emph{and} all the queried sites beyond $N$. Conditional entropy is continuous and concave in a finite joint law. Since each $F_i$ is continuous, compactness of the space of laws and the downward interval in $h$ give a compact convex set.

\begin{theorem}[Simultaneous realization]\label{th:main}
For every finite $F$, the sets $K_N(F)$ converge in Hausdorff distance to a compact convex set $K(F)$. For a countable list of tests define $(u,h)\in K(F)$ to mean
\[
        ((u_1,\ldots,u_p),h)\in K(F^1,\ldots,F^p)
        \quad\text{for every }p.
\]
Use coordinatewise limits in the definition of $E_F(u)$. For either kind of list, $E_F(u)$ is nonempty exactly when $(u,0)\in K(F)$. In that case
\begin{equation}\label{eq:dimension}
           \HH E_F(u)=\frac{1}{\log\kappa}\max\{h:(u,h)\in K(F)\}.
\end{equation}
For every feasible $(u,h)$ there is one probability $\rho$ with $\rho(E_F(u))=1$ and
\begin{equation}\label{eq:info}
   \liminf_{n\to\infty}\frac{-\log\rho[x_1\ldots x_n]}n\ \ge h
                   \qquad\text{for }\rho\text{-almost every }x .
\end{equation}
\end{theorem}

For finite $F$ the support function in the direction $(\theta,1)$ is
\begin{equation}\label{eq:pressure}
 P(\theta)=\lim_{N\to\infty}\frac1{L_N}\sup_\nu
 \sum_{i\le N}\frac{H_\nu(X_i\mid X_{<i})+\theta\cdot\E_\nu F_i}{i}.
\end{equation}
Thus the numerator of \eqref{eq:dimension} is
$\inf_\theta(P(\theta)-\theta\cdot u)$ on its domain. Indeed the upper boundary, extended by $-\infty$ off the projection, is closed and concave, so concave biconjugation applies. A finite minimizing tilt is unnecessary. We make no differentiability assumption on $P$.

\begin{example}[One sampled subsequence]\label{ex:even}
For $F_i=\psi(x_{2i})$, independence maximizes the entropy at fixed one-site marginals. At even sites $2i\le N$ the score has twice the weight of the entropy. Terms with $N/2<i\le N$ have bounded total score weight. Optimizing separately gives
\[
 P(\theta)=\tfrac12\log m+\tfrac12\log\sum_{a\in\A}\exp(2\theta\cdot\psi(a)).
\]
For the binary indicator of a one the dimension in $d_2$ is
$(\log 2+H_{\rm bin}(u))/(2\log 2)$, where $H_{\rm bin}(u)=-u\log u-(1-u)\log(1-u)$ with $0\log 0=0$. Even at $u=0$ the odd positions contribute $1/2$. Under independent uniform digits the log moment per observation at length $n$ is $\log(m^{-1}\sum_a e^{\theta\cdot\psi(a)})$. That calculation sees none of the free odd digits.
\end{example}

\subsection{Relation to earlier spectra}
Kenyon, Peres and Solomyak \cite[\S2, Propositions 2.3--2.5]{KPS} obtained a variational principle for multiplicatively invariant sets using independent copies of a measure on a sequence of multiplicative positions. For a semigroup generated by finitely many distinct primes, Peres, Schmeling, Seuret and Solomyak \cite[(9), Theorem 2.2]{PSSS} gave both the prefix-entropy and the conditional-entropy forms. If $\ell_j$ are the semigroup elements in increasing order, the conditional weights are proportional to $1/\ell_j$.

There is a second precedent for the weights. Barral and Feng \cite[Lemma 5.1, Theorem 5.5(1)]{BF} treat sums of averages taken at different speeds on a full shift with a chain of factors. Once we have split the sites into bounded pieces, their theorem gives the spectrum of the retained observations. Section~\ref{s:body} identifies the speeds and exhibits a boundary target lost at every fixed split. To recover such targets we pass from the harmonic optimization to a single law for the original observations in Section~\ref{s:realize}.

Peres and Solomyak \cite[(2), Theorem 1]{PS} computed the spectrum for $x_i x_{2i}$ on the binary shift. Liao and Rams \cite[Theorem 1.3]{LRnormal} computed the Bowen entropy of the same level sets intersected with the normal sequences. In Theorem~\ref{th:main} normality amounts to prescribing frequency $2^{-|w|}$ for every consecutive binary word $w$ alongside the pair average.

Fan, Schmeling and Wu \cite[Theorem 1.1]{FSW} established the spectrum for one-letter observations along $i,qi,\ldots,q^{l-1}i$ using nonlinear transfer operators and telescopic product measures. They discuss vectors and additional times in \cite[\S10]{FSW}. Kifer \cite[(2.21)--(2.25), Propositions 2.5 and 2.7]{Kif} obtained digit and adjacent-digit profile formulas under product hypotheses for a different class of time sequences. For the affine times in \eqref{eq:row} one can simply prescribe every tuple indicator, including the indicators at simultaneous offsets $+1$, and test feasibility by Theorem~\ref{th:main}.

The questions about finite-type and $\beta$ dynamics and nonlinear cookie cutters at the end of \cite[\S10]{FSW} are closely related. As Fan points out in \cite[\S6.4]{Fan}, even the derivative of a nonlinear branch can require many symbols. Theorem~\ref{th:main} allows this dependence in the same optimization as the original observations. Sections~\ref{s:repair}--\ref{s:geometry} give the precise transfers, including the choice of coding at endpoints. They address feasibility and Hausdorff dimension for these systems.

We also consider rules that must hold at every row. Ban, Hu and Lai \cite[Theorems 1.4--1.5]{Beatty} give dimension formulas and an equality criterion for Beatty pairs under their matrix and component-frequency hypotheses. Ban, Lai and Wu \cite[Theorems 2.2--2.3, Corollary 2.4]{BLW} approximate a successor/doubling system by finite tree models under a replacement property and evaluate those models under further spectral hypotheses. Appendix~\ref{s:tree} derives the spectral formula for their even block lengths under replacement alone.

An independent question is when counts of admissible prefixes give the Hausdorff dimension. Under individual zero replacement and bounded pattern size and incidence, Theorem~\ref{th:gap} gives a lower bound on the entropy loss at two lengths in terms of the number of crossing patterns. Theorem~\ref{th:diam} turns this into a diameter criterion for rounded affine rules. Example~\ref{ex:coupled} applies it to a local exclusion coupled to the multiplicative triple considered by Ban, Hu and Lin \cite[(1.41), \S4]{BHL}.

\section{Splitting the observations into bounded pieces}\label{s:split}
Write $\operatorname{dens}S=\lim_{n\to\infty}|S\cap[1,n]|/n$ when the limit exists. We first record a fact that also decides which long-range exclusions can recur in Section~\ref{s:arithmetic}.

\begin{lemma}[Frequencies of floor tests]\label{le:freq}
Start with an integer $t$ and real constants. In a bounded number of operations allow addition, multiplication by constants, floors and branching on comparisons, with finitely many branches. The set of positive integers $t$ reaching any specified branch outcome has a natural density. An outcome of density zero occurs only finitely often.
\end{lemma}
\begin{proof}
On each branch, after finitely many subdivisions, every expression is $\alpha t+g$, where $g$ is a bounded affine function of finitely many phases $\fr{\xi t}$ (fractional parts). Indeed
\[
       \floor{\alpha t+g}=\alpha t-\fr{\alpha t}
                                +\floor{\fr{\alpha t}+g}.
\]
The last floor uses finitely many comparisons. Different leading coefficients settle a comparison for all large $t$, and equal ones leave an affine test.

Choose a rational basis $1,\theta_1,\ldots,\theta_d$ for the span of $1$ and all the phase frequencies. With a common denominator $q$, write $\xi=(h_0+\sum h_j\theta_j)/q$ with integral coefficients. On $t=qz+r$ the phase becomes
$\fr{r\xi+\sum h_j\fr{z\theta_j}}$.
After subdividing the unit cube, all tests are affine in $\fr{z\theta}$, with fractional parts taken coordinatewise. Identical equalities are decided according to the specified rule. All remaining boundaries lie on finitely many proper hyperplanes. The vectors $\fr{z\theta}$ are equidistributed, since the average of each nonconstant Fourier character tends to zero by a geometric sum. This proves the frequency assertion on each progression, including the residue-only case $d=0$.

A zero-volume outcome is confined to the proper hyperplanes. If $a\cdot\fr{z\theta}=c$ with $a\ne0$ held infinitely often, the integer vectors $(z,\floor{z\theta},1)$ at the hits would be orthogonal to $(a\cdot\theta,-a,-c)$. A finite spanning subset of these vectors has a nonzero \emph{rational} normal $(r',b,s)$ by elimination over $\Q$. Dividing the orthogonality identity by $z$ along the hits gives $r'+b\cdot\theta=0$. Independence forces $r'=b=0$, then $s=0$, a contradiction.
\end{proof}

\begin{lemma}[Finite pieces]\label{le:split}
Fix finitely many maps $s(i)=\floor{ri+b}$ as in \eqref{eq:row}, including $s(i)=i$. Given $\delta>0$, partition $\N$ into pieces of uniformly bounded size and discard a set of base indices of density at most $\delta$. All the sites of every retained row lie in one piece. There are finitely many types $\tau$ of pieces. A type records the ordered sites, which are retained bases, and the ordered slots of their rows within the piece. With $t$ the least site, the positions satisfy
\[
        p_{\tau j}(t)=a_{\tau j}t+O(1),\qquad
        1=a_{\tau1}\le\cdots\le a_{\tau k_\tau}.
\]
The leading coefficients are part of the type, and the set of least sites of each type has a density $d_\tau$.
\end{lemma}

\begin{proof}
The main step is to give each site a label so that multiplying its position by a slope translates its label, apart from a small exceptional set. This is related to tower constructions for commuting maps \cite[Theorem 1.2]{AC}. We give a direct construction to control rounding and the frequencies of the resulting pieces.

\smallskip\noindent\emph{Labels.}
The finitely generated multiplicative subgroup of $\R_{>0}$ generated by the slopes is free abelian, being torsion free. Write $r=\gamma^{v(r)}$ in a basis, with $v(r)\in\Z^d$, and $a_c=\gamma^c$. Set
\[
 B=\{0,\ldots,M-1\}^d,\qquad
 B^+=\bigcup_r(B+v(r)),\qquad B^-=\bigcap_r(B+v(r)).
\]
Since the identity is included, $B^-\subset B\subset B^+$. The translates are fixed relative to $M$, so $|B^-|/|B^+|\to1$. In rank zero a constant label suffices.

Divide the circle into $Q$ equal half-open intervals, ordered by a uniform random permutation. At $t$ find $c\in B$ for which the bin of $\fr{a_ct/P}$ comes first in that order, using lexicographic tie breaking. Put $C(t)=(M-1,\ldots,M-1)-c$. Choose a large real $P>0$ so that
\[
        |a_c(s(t)-rt)|/P\le\eta\quad(c\in B)
\]
for every slot and every $t$, and so that $a_c/P$ is irrational for every $c\in B^+$ and $(a_c-a_e)/P$ is irrational for all distinct $c,e\in B^+$. Only countably many choices are excluded by irrationality.

Two phases indexed by $B^+$ occupy the same bin on a set of upper density at most $2\binom{|B^+|}2/Q$, by equidistribution of each difference and a union bound. Some phase is within $\eta$ of a bin endpoint on a set of upper density at most $2\eta Q|B^+|$. Otherwise the bins compared at $s(t)$ coincide exactly with those indexed at $t$ by $B+v(r)$. With probability $|B^-|/|B^+|$ the first bin over the union has its index in the intersection. If that index is $e$, the minimizer at $s(t)$ is $e-v(r)$, giving simultaneously
\begin{equation}\label{eq:labels}
                 C(s(t))=C(t)+v(r).
\end{equation}
For each fixed permutation all the failure sets have densities by Lemma~\ref{le:freq}. Choose $M,Q,\eta,P$ in this order and average over the finitely many permutations to fix one with failure density below $\delta/2$. Discard failures and the finite initial rows with nonpositive slots or prescribed exceptions.

\smallskip\noindent\emph{Cutting at a common scale.}
Set $y_t=t/a_{C(t)}$. For each remaining row,
\[
         y_{s(t)}-y_t=(s(t)-rt)/a_{C(s(t))}.
\]
The absolute values are bounded by a constant $D$. Divide the $y$-axis into intervals of length $T>2D$ with a common phase. Discard rows whose base lies within $D$ of an endpoint in this coordinate. For each phase the loss has a density by Lemma~\ref{le:freq}. Averaging over the phase and passing to the limit by bounded convergence gives additional loss at most $2D/T$ for some phase. Choose $T$ so this is below $\delta/2$. Join all sites of each retained row in a clique. Each connected component, including an isolated site, belongs to a single interval. Each interval contains at most $\sum_{c\in B}(Ta_c+2)$ sites.

\smallskip\noindent\emph{Types.}
To find rows incident to a site $z$ in slot $s$, test the integers in $[(z-b)/r,(z+1-b)/r)$, using bounded offsets from the floor of the left endpoint. Check positivity and whether the row was retained. From a proposed least site $t$ explore the component to the bound just proved, inspecting incident rows also at the last sites. Coincidences, ordering, minimality and all slot identifications are decided by bounded tests of the kind in Lemma~\ref{le:freq}. Every path of this exploration gives a positive linear coefficient times $t$ plus a bounded error. Refine the types by the finite branches of the exploration. Apart from finite exceptions, ordering forces the asserted inequalities of coefficients. Exceptional pieces can be assigned separate types with all coefficients one. The lemma on frequencies now gives $d_\tau$.
\end{proof}

\section{Harmonic optimization and the upper bound}\label{s:body}
For a cylinder vector $F$, fix the partition of Lemma~\ref{le:split}, using the union of all lists with the identity. Write $G_i=F_i$ at retained bases, $G_i=0$ elsewhere. For a type $\tau$ choose a law $\mu_\tau$ on $\A^{k_\tau}$ and write $Z_j$ for its coordinate maps. The function $G_{\tau j}$ on these words reads the appropriate slots if $j$ is a retained base, and is zero otherwise. Define $K_*$ by varying these laws in
\begin{equation}\label{eq:piece}
 \begin{split}
 u&=\sum_\tau d_\tau\sum_{j=1}^{k_\tau}
                   \frac{\E_{\mu_\tau}G_{\tau j}}{a_{\tau j}},\\
 0\le h&\le\sum_\tau d_\tau\sum_{j=1}^{k_\tau}
                   \frac{H_{\mu_\tau}(Z_j\mid Z_{<j})}{a_{\tau j}} .
 \end{split}
\end{equation}
Every site counts for entropy, including a site whose own observation was discarded.

\begin{proposition}\label{pr:body}
For a fixed partition, $K_N(G)\to K_*$. The right sides of \eqref{eq:piece} are the ordinary limiting means of expected scores and conditional entropies under independent piece laws $\mu_\tau$. The sets $K_N(F)$ converge for every finite vector of tests.
\end{proposition}
\begin{proof}
Sample independently one word in each piece, with common law within each type. The conditional entropy at a site given the entire preceding sequence equals that given the preceding sites of its piece. The number of occurrences of slot $j$ of type $\tau$ through $n$ is
$d_\tau n/a_{\tau j}+o(n)$, by counting roots through $n/a_{\tau j}+O(1)$. This proves the assertion on ordinary means. Their averages with weights $1/i$ have the same limits by partial summation, uniformly in all the laws since there are only finitely many bounded summands. Thus every point of $K_*$ is approximated, lowering the entropy coordinate slightly if necessary.

Conversely, let $\nu$ be arbitrary. Replacing it by the product of its piece marginals $\mu_t$ preserves the retained expectations and can only raise conditional entropy, since conditioning on the other pieces is removed. For each slot of a fixed type the weights satisfy
\begin{equation}\label{eq:replacement}
 \sum_{t\text{ of type }\tau}
 \left|\frac{\ind_{\{p_{\tau j}(t)\le N\}}}{p_{\tau j}(t)}
             -\frac{\ind_{\{t\le N\}}}{a_{\tau j}t}\right|=O(1).
\end{equation}
Indeed on the common range the errors are $O(t^{-2})$, and the two cutoffs differ by an interval of bounded harmonic weight. The constant may depend on the partition. Consequently all slots can be evaluated using the same average law
\[
   \bar\mu_{\tau,N}=
       \frac{\sum_{t\le N\text{ of type }\tau}\mu_t/t}
            {\sum_{t\le N\text{ of type }\tau}1/t}
\]
when the denominator is positive. Divided by $L_N$, the denominator tends to $d_\tau$. Expectations are linear and conditional entropy is concave in the joint law. Thus the averaged law attains the required scores up to $o(1)$ and an entropy ceiling at least the required height minus $o(1)$. Types of density zero contribute $o(1)$. The estimates are uniform in $\nu$, proving the reverse inclusion in Hausdorff distance.

Use the maximum norm in the space of scores and heights. The same law in \eqref{eq:body} gives
\[
             \limsup_N\hd(K_N(F),K_*)\le\delta\sup_{i,x}\norm{F_i(x)}
\]
since the discarded set has harmonic upper density at most $\delta$. This gives the Cauchy criterion for cylinder observations as $\delta\downarrow0$. A uniform approximation of the tests within $\eps$ moves each set by at most $\eps$, proving convergence in general. Compactness and convexity pass to the limit.
\end{proof}

\paragraph{The spectrum for a fixed partition.}
Order the pieces of each type by their least sites. Form letter $s$ of a new full shift by grouping the $s$-th word of every type with $d_\tau>0$. In the construction of Lemma~\ref{le:split} the other types account for only finitely many sites by Lemma~\ref{le:freq}. Write $Z^\tau(s)$ for the word of type $\tau$ in letter $s$ and put
\[
               v_{\tau j}=d_\tau/a_{\tau j}.
\]
An original prefix of length $n$ reads slot $(\tau,j)$ for roots $t\le n/a_{\tau j}$ up to $O(1)$ exceptions near the cutoff. This gives the first $v_{\tau j}n+o(n)$ letters in that slot up to the same exceptions. Thus, uniformly in the sequence,
\[
 \frac1n\sum_{i\le n}G_i(x)
   =\sum_{\tau,j}\frac{1}{\floor{v_{\tau j}n}}
      \sum_{s\le\floor{v_{\tau j}n}}v_{\tau j}G_{\tau j}(Z^\tau(s))+o(1),
\]
where the outer sum runs over positive speeds. Only the \emph{sum} of these averages has to converge.

List the distinct speeds as $0<c_1<\cdots<c_q$ and set $c_0=0$. At step $l$ project each letter onto the slots of speed at least $c_l$, keeping ties together. These nested one-block factors have metric weights $(c_l-c_{l-1})/\log\kappa$ in the notation of Barral and Feng \cite[Lemma 5.1]{BF}. For a single speed one may repeat the identity factor with weight zero. A closed ball of radius $\kappa^{-n}$ reads each slot through $\lceil v_{\tau j}n\rceil$ letters. The set of digits read differs from $[1,n]$ by $o(n)$ sites. Hence each such ball and each original $n$-cylinder can be covered by $\exp(o(n))$ sets of the other kind at that scale. The recoding preserves Hausdorff dimension.

Apply \cite[Theorem 5.5(1)]{BF} to the displayed sum of one-letter averages. At fixed type marginals $\mu_\tau$ of an invariant law, independence between letters and between types preserves all the integrals and maximizes every projected entropy rate. Indeed each rate is bounded by the sum of the corresponding one-letter marginal entropies, with equality for this product. For each type the weighted contribution, multiplied by $\log\kappa$, is
\[
 \sum_{j=1}^{k_\tau}(v_{\tau j}-v_{\tau,j+1})H_{\mu_\tau}(Z_1,\ldots,Z_j)
   =\sum_{j=1}^{k_\tau}v_{\tau j}H_{\mu_\tau}(Z_j\mid Z_{<j}),
 \qquad v_{\tau,k_\tau+1}=0 .
\]
This gives feasibility and the dimension from \eqref{eq:piece} for $G$. With the type alphabets restricted to the allowed words in Appendix~\ref{s:periodic} and no score constraint, the same calculation gives the Hausdorff objective in \eqref{eq:per} for $\kappa=m$ \cite[Remark 5.6]{BF}.

\paragraph{A boundary target lost at every fixed partition.}
On the binary shift let $F_i$ indicate that $x_ix_{i+1}=x_ix_{2i}x_{3i}=0$ as in Example~\ref{ex:coupled}. Fixing the even digits to zero and choosing independent fair odd digits gives score one everywhere and prefix masses $2^{-\lceil n/2\rceil}$ on the support. Thus $\HH E_F(1)\ge1/2$ in $d_2$. If every piece has at most $M$ sites, $M$ consecutive retained bases would put $M+1$ consecutive sites in one piece via the pairs $(i,i+1)$. Thus at least one score in each block of $M$ bases is set to zero. The score coordinate in $K_*$ is at most $1-1/M$. Even as the joint sets converge, the fiber at $1$ stays empty in every such approximation. This obstruction uses the convention $G_i=0$ at discarded bases.

\subsection{Necessity and dimension upper bound}
The sets $K_N$ and their limits project compatibly when tests are omitted. At fixed targets the feasible height intervals for successive finite lists are nested in $[0,\log m]$. If nonempty they have an intersection with a largest element. Each $x\in E_F(u)$ gives $(u,0)\in K(F)$ by using a point mass and partial summation.

For $0<s<\HH E_F(u)$ take a Frostman probability $\nu$ on a compact subset of $E_F(u)$ of dimension greater than $s$. Here and below we use compact approximation of Hausdorff dimension for analytic sets and Frostman's lemma \cite{Mattila}. In the symbolic case one may equivalently embed the shift in a separated equal-ratio Cantor set with ratio $a<1/m$, scaling dimensions by $\log\kappa/\log(1/a)$, and pull the measure back. The level set is Borel. The cylinder bounds imply $H_n=H_\nu(X_1,\ldots,X_n)\ge sn\log\kappa-O(1)$. The chain rule gives
\begin{equation}\label{eq:parts}
 \sum_{i\le N}\frac{H_\nu(X_i\mid X_{<i})}{i}
   =\frac{H_N}{N}+\sum_{i<N}\frac{H_i}{i(i+1)}
   \ge s\log\kappa\,L_N-O(1).
\end{equation}
Bounded convergence gives convergence of the ordinary expected averages, hence also of their $1/i$-weighted counterparts. Passing to each finite projection puts $(u,s\log\kappa)$ in $K(F)$. This proves the upper bound, with the point-mass argument covering dimension zero.

\section{Realizing ordinary limits simultaneously}\label{s:realize}
Fix $(u,h)\in K(F)$. We prove \eqref{eq:info}. A finite list may be continued by zeros. At each accuracy we have a law made of independent finite words. A direct change of law after a large prefix can sever many of the rows used to control the average. Instead we change the law gradually on a logarithmic scale, with the same random threshold for all sites of a piece. Only one of the two successive partitions is needed to coordinate the change.

\subsection{Choosing the laws and time scales}
At stage $p$ approximate the first $p$ tests within $1/p$ in maximum norm by a cylinder vector $F^{(p)}$. Use a list of slots including the identity and all previous lists, allowing unused slots. Put $B_p=\sup_{i,x}\norm{F_i^{(p)}(x)}$. Apply Lemma~\ref{le:split} with loss at most $1/(p(1+B_p))$. Write $G^{(p)}$ for the retained observations, $D_p(i)$ for the indicator of a discarded row and $M_p$ for the maximum piece size. Proposition~\ref{pr:body} and uniform approximation give an independent product of piece laws $\nu_p$ for which
\begin{equation}\label{eq:models}
 \begin{split}
 \lim_{n\to\infty}\frac1n\sum_{i\le n}\E_{\nu_p}G_i^{(p)}
     &=u_{1:p}+e_p,\qquad \norm{e_p}\le 2/p,\\
 \lim_{n\to\infty}\frac1n\sum_{t\le n}h_p(t)
     &\ge h-2/p,\qquad
 h_p(t)=H_{\nu_p}(X_t\mid X_{<t}).
 \end{split}
\end{equation}
Here $u_{1:p}$ denotes the first $p$ targets. Fix all these laws before choosing time scales.

Let $S_k=[2^k,2^{k+1})\cap\N$. Choose integers $k_p$ successively, with $k_{p+1}-k_p\ge p$ and $\max_{j\le p+1}M_j\le 2^{k_p/4}$. Require also that on \emph{every subinterval} of $S_k$, $k\ge k_p$, the sum of each of the following sequences differs by at most $2^k/p$ from interval length times its limiting mean.
\[
  D_j(t),\qquad h_j(t),\qquad
  \E_{\nu_j}(G_t^{(j)})_\ell,\qquad j=p,p+1,\quad 1\le\ell\le p .
\]
This is possible by subtracting two prefix sums of the form $an+o(n)$ for each of finitely many sequences. In particular the estimates apply when an average stops partway through a change of law.

Sample $Y^p$ independently with laws $\nu_p$. Independently of all the words, give each piece at each stage an independent uniform tag in $[0,1]$. Write $U_p(t)$ for the tag of the piece of $t$ at stage $p$. For $t\in S_k$ with $k_p\le k<k_{p+1}$ put
\begin{equation}\label{eq:select}
 q_k=\min\{1,(k-k_p)/p\},\qquad
 J(t)=
 \begin{cases}
 p+1,&U_p(t)<q_k,\\
 p,&U_p(t)\ge q_k,
 \end{cases}
 \qquad X_t=Y^{J(t)}_t .
\end{equation}
Fill the finite initial segment deterministically, with assigned entropy zero. The selectors are independent of the words. Figure~\ref{fig:tags} illustrates why sharing tags matters.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth,line cap=round,line join=round]
\node[anchor=west,text=deep,font=\small\bfseries] at (-.56,4.18) {Selection probabilities};
\node[anchor=west,text=deep,font=\small\bfseries] at (7.30,4.18) {One tag for both sites};
\begin{scope}[shift={(0,.53)},x=.95cm,y=.48cm]
 \fill[teal!9] (2,-.05) rectangle (3,6);
 \fill[brick!8] (3,-.05) rectangle (4,6);
 \foreach \j in {0,3,6}{\draw[deep!23] (0,\j)--(7,\j);}
 \draw[->,deep] (0,-.02)--(0,6.5) node[anchor=east] {$q_k$};
 \draw[->,deep] (-.02,0)--(7.38,0);
 \foreach \j/\lab in {0/0,3/{1/2},6/1}{\node[left] at (0,\j) {$\lab$};}
 \foreach \j in {0,...,6}{
   \draw[deep,line width=1.1pt] (\j,\j)--++(1,0);
   \node[below] at (\j+.5,0) {$\j$};
 }
 \foreach \j in {1,...,6}{\draw[deep!55,dashed] (\j,\j-1)--(\j,\j);}
 \draw[teal,line width=1.7pt] (2,2)--(3,2);
 \draw[brick,line width=1.7pt] (3,3)--(4,3);
 \node[teal,above] at (2.5,2) {$i$};
 \node[brick,above] at (3.5,3) {$2i$};
 \node at (3.5,-1.54) {Shell offset $k-k_p$};
\end{scope}
\begin{scope}[shift={(8.1,.53)},y=.48cm]
 \fill[teal!16] (0,0) rectangle (.64,2);
 \fill[brick!28] (0,2) rectangle (.64,3);
 \fill[deep!9] (0,3) rectangle (.64,6);
 \draw[deep] (0,0) rectangle (.64,6);
 \draw[teal,line width=1pt] (0,2)--(.64,2);
 \draw[brick,line width=1pt] (0,3)--(.64,3);
 \foreach \j/\lab in {0/0,2/{2/6},3/{3/6},6/1}{
   \node[anchor=east] at (-.04,\j) {$\lab$};
 }
 \foreach \j in {1,2.5,4.5}{\draw[deep!60] (.65,\j)--(1.04,\j);}
 \node[right] at (1.04,1) {Both use $Y^{p+1}$};
 \node[right,text=brick] at (1.04,2.5) {Different models};
 \node[right] at (1.04,4.5) {Both use $Y^p$};
 \node[anchor=west] at (-.7,-1.54) {Uniform tag $U_p(i)=U_p(2i)$};
\end{scope}
\end{tikzpicture}
\caption{Selecting the next model for $p=6$ and $k_{p+1}-k_p\ge7$. The two sites of a retained pair $(i,2i)$ in consecutive shells have thresholds $2/6$ and $3/6$. Reading both against one uniform tag, the selectors differ only on the middle strip of length $1/6$. Independent tags would give disagreement probability $1/2$ for these same thresholds.}
\label{fig:tags}
\end{figure}

\subsection{Expected averages}
Fix $\ell$ and first work with the approximation $f_i=(F_i^{(j)})_\ell$ at one \emph{fixed} stage $j\ge\ell$. There is a constant $R$ such that, for every sufficiently large $i\in S_k$, each of its slots lies in $S_{k'}$ for $|k'-k|\le R$. This uses both positivity and finiteness of the slopes.

Consider $k_p\le k<k_{p+1}$ with $p\ge j$. When row $i$ is retained at stage $p$ and a slot lies in the same range of shell numbers, the two sites share the tag $U_p(i)$. Hence their selectors differ with probability at most $R/p$. If the slot crosses an end of that range, both selectors equal the common intermediate law except with probability $O_R(1/(p-1))$. Indeed in the last $R$ shells before a boundary the old threshold is within $R/(p-1)$ of one, and in the first $R$ after it the new threshold is within $R/(p-1)$ of zero. For large $p$ at most one boundary can be crossed. The discarded bases in $S_k$ number $O(2^k/p)$. A union bound over the fixed list therefore gives
\begin{equation}\label{eq:mix}
 \sum_{i\in I}\E f_i(X)=
 (1-q_k)\sum_{i\in I}\E_{\nu_p}f_i+
 q_k\sum_{i\in I}\E_{\nu_{p+1}}f_i+o_j(2^k)
\end{equation}
uniformly over subintervals $I\subset S_k$ as $p\to\infty$. To see this, compare $f_i(X)$ to $f_i(Y^{J(i)})$. Their difference is bounded by twice the uniform bound of $f$ times the disagreement indicator. The latter word evaluation has exactly the displayed mixture as its expectation before any conditioning on agreement.

For $a=p,p+1$ replace $f_i$ on the right by $(F_i^{(a)})_\ell$ at cost at most $1/j+1/a$ per row. Discarding then costs at most a fixed bound for this coordinate times the number of discarded bases. By the choices of $k_p$ and \eqref{eq:models}, the result in \eqref{eq:mix} is
$|I|u_\ell+O(2^k/j)+o_j(2^k)$, with the constant in the first error independent of $j$. The original test is within $1/j$ of $f$. Sum over the complete and final partial shells of a prefix, using $\sum_{k\le K}2^k<2^{K+1}$. First send the prefix length to infinity, then $j$ to infinity. The expected averages converge to $u_\ell$. For the entropy, the single-site expectation in $S_k$ is $(1-q_k)h_p(t)+q_k h_{p+1}(t)$. The shell estimates and \eqref{eq:models} give a sum over $I$ of at least $h|I|-O(2^k/p)$. Summing as above gives
\begin{equation}\label{eq:entlim}
        \liminf_n\frac1n\sum_{t\le n}\E h_{J(t)}(t)\ge h .
\end{equation}

\subsection{From expectation to one measure}
For a fixed cylinder observation the sum through $n$ reads only positions $t\le Cn$ for a fixed $C$. Each site occurs in boundedly many rows, since the inverse interval of a slot has length $1/r$. Regard each independent tag and each independent piece word as one input $z$. Count by $b_z$ the relevant sites potentially using $z$, counting at each site both possible words and its one tag. Thus
\[
        \sum_z b_z\le3Cn,\qquad \max_z b_z=O(n^{1/4}).
\]
For the latter bound, at any such site the size of either piece is at most $2^{k_p/4}\le t^{1/4}$. Changing one input alters the sum by at most a fixed constant times $b_z$. The sum of squared oscillation bounds is $O(n^{5/4})$. The bounded differences inequality therefore bounds the probability of deviation at least $\eps n$ by $2\exp(-c\eps^2 n^{3/4})$ for some $c>0$. Equivalently, reveal the independent inputs in order and apply the exponential martingale bound to the successive conditional expectations, whose conditional ranges have those lengths. The same estimate applies to $\sum_{t\le n}h_{J(t)}(t)$.

These bounds are summable. Intersect the probability-one conclusions for all fixed approximants and rational positive tolerances. Uniform approximation gives all the target limits almost surely, and \eqref{eq:entlim} holds almost surely with the expectations removed. By Fubini fix tags with this entropy bound for which almost every choice of the words still gives all the limits. Denote the resulting law by $\rho$.

With the tags fixed, group all selected positions of the same piece of the same model together, even across a change of stage. The resulting restricted words are independent. At a selected site their past in this word is a subset of its past in the original model, and the past in other words is independent. Conditioning on fewer sites can only increase Shannon entropy, so
\begin{equation}\label{eq:fixed}
              H_\rho(X_1,\ldots,X_n)\ge\sum_{t\le n}h_{J(t)}(t).
\end{equation}
For pointwise control, the cylinder information $I_n=-\log\rho[X_1\ldots X_n]$ is a sum of independent terms, one per restricted word. For a restriction to $r\ge1$ sites the information $I$ satisfies
\[
       \PP(I>r\log m+w)\le e^{-w}\quad(w\ge0),
       \qquad \E I^2\le(r\log m)^2+2r\log m+2,
\]
by counting at most $m^r$ possible words and integrating the tail. Over the prefix $\sum r\le n$, $\max r\le n^{1/4}$, whence $\Var I_n=O(n^{5/4})$. Chebyshev's inequality on $n=l^2$ gives summable probabilities $O_\eps(l^{-3/2})$ for linear deviations. It follows from \eqref{eq:fixed} that $\liminf_l I_{l^2}/l^2\ge h$ almost surely. Monotonicity of cylinder information and $(l+1)^2/l^2\to1$ give \eqref{eq:info} at every length. Restricting to a positive-mass set with the eventual cylinder bound $e^{-n(h-\eps)}$ uniform in $n$ proves the dimension lower bound by mass distribution. This completes Theorem~\ref{th:main}.

\subsection{Two ways to evaluate the support function}\label{s:pressure}
For finite cylinder tests the optimization \eqref{eq:pressure} has an exact recursion. Given $x_{\le N}$, set $W_{N+1}$ equal to the maximum of $\sum_{i\le N}\theta\cdot F_i(x)/i$ over the remaining queried coordinates. Then for $t=N,\ldots,1$ put
\[
 W_t(x_{<t})=\frac1t\log\sum_{a\in\A}\exp\big(tW_{t+1}(x_{<t},a)\big).
\]
The value before passage to the limit is $W_1/L_N$. The terminal maximum is legitimate because later sites carry no entropy reward. Each backward step maximizes expected continuation plus conditional entropy divided by $t$, by the log-sum formula.

For $F_i=\phi(x_i,x_{qi})$ with integer $q\ge2$, the recursion simplifies. Let $v$ be the unique fixed point of the sup-norm contraction
\[
 v(a)=q^{-1}\log\sum_{b\in\A}\exp\big(q\theta\cdot\phi(a,b)+v(b)\big).
\]
Then $P(\theta)=(1-1/q)\log\sum_a e^{v(a)}$. Indeed the scores $i>N/q$ have bounded total weight. For $qi\le N$ use
\[
 H(X_{qi}\mid X_{<qi})+\E\big[q\theta\cdot\phi(X_i,X_{qi})+v(X_{qi})\big]
                      \le q\E v(X_i).
\]
Divide by $qi$ and sum. Only the $v$ terms at roots $q\nmid i$ and a bounded harmonic interval at the leaves remain. At each root maximize $H(X_i\mid X_{<i})+\E v(X_i)$. Equality in these log-sum bounds holds for independent roots with probabilities proportional to $e^v$ and fresh child transitions proportional to $\exp(q\theta\cdot\phi(a,b)+v(b))$. Roots have harmonic density $1-1/q$. For scalar $\phi$ this gives $P(\theta)=P_\phi(q\theta)/q$ in the notation of \cite[(5), (7)]{FSW}, with $\psi_{q\theta}=e^v$.

\section{From rare violations to exact constraints}\label{s:repair}
For a set of sequences $X$ write $E_X(u)=X\cap E_F(u)$. We will add tests with target zero, always computing \eqref{eq:body} on an auxiliary \emph{full} shift. To justify this operation one must turn rare violations into exact admissibility without losing information.

\begin{lemma}[Sparse changes]\label{le:repair}
If $x$ and $y$ differ at $o(n)$ sites among the first $n$ then they have the same ordinary test limits whenever these exist. Suppose a probability $\rho$ satisfies \eqref{eq:info}, and a Borel map on a full-measure set makes only such changes. For each $0<\eps<1/2$ one may restrict $\rho$ to a positive-mass set, normalize and push forward so that all image cylinders of length $n$ have masses at most
\begin{equation}\label{eq:cost}
 C_\eps\exp\{-n(h-\eps-H_{\rm bin}(\eps)-\eps\log m-o(1))\}.
\end{equation}
\end{lemma}
\begin{proof}
The first $n$ observations of any fixed cylinder test use sites through $Cn$ with bounded multiplicity, and the assertion passes to uniform limits. Restrict to a positive-mass set on which, for all sufficiently large $n$, the number of changes is at most $\eps n$ and the original cylinder masses are at most $e^{-(h-\eps)n}$. Such sets for increasing starting thresholds exhaust a full-measure set. Each possible image prefix has at most
$\sum_{j\le\eps n}\binom nj m^j$ source prefixes, of exponential rate at most $H_{\rm bin}(\eps)+\eps\log m$. This proves \eqref{eq:cost} even if the changes use the entire sequence.
\end{proof}

\subsection{Common replacement rules}
Fix finitely many lists as in \eqref{eq:row}, with one nonempty allowed relation per list, imposed at every positive base with all sites positive. A symbol $*$ is individually safe if it can replace any single entry of any allowed tuple while preserving membership. We can also allow some relations on $(i,i+1,2i)$ with the weaker condition of Ban, Lai and Wu \cite[Definition 2.1]{BLW}, namely
\begin{equation}\label{eq:blw}
 (a,b,c)\text{ allowed}\quad\Longrightarrow\quad
 (a,*,c),\ (a,b,*),\ (*,b,*)\text{ allowed}.
\end{equation}
Use the same symbol for all rules. On admissible bases take each violation indicator as an extra test, setting it to zero otherwise.

\begin{corollary}\label{co:safe}
Under these assumptions, feasibility and \eqref{eq:dimension} for $E_X(u)$ are given by adding the violation tests with target zero.
\end{corollary}
\begin{proof}
The upper bound follows by inclusion. For the lower bound, start with Theorem~\ref{th:main} and mark all sites of all violating rows. This set $W$ has density zero, since a row touching $[1,n]$ has base at most $Cn+O(1)$ and the number of rules and sites per row is bounded. In the presence of \eqref{eq:blw}, replace $W$ by $\bigcup_{j\ge0}2^j W$. This still has density zero, as the first $H$ dilates do and the rest lie in $2^H\N$. Set all marked sites to $*$. Formerly violating rows become all stars, a legal tuple by nonemptiness and replacement. On previously legal triples, whenever the first entry changes the third is also marked. The other permitted changes in \eqref{eq:blw} cover all possibilities, even at coincident sites. The repair is Borel. Apply Lemma~\ref{le:repair} and let $\eps$ decrease to zero.
\end{proof}

\subsection{All one-sided shifts of finite type}
A contrast explains why extra tests are sometimes necessary. In the binary shift defined by $x_i=x_{i+1}$, the concatenation of $0^j1^j$ for $j=1,2,\ldots$ has limiting mean $1/2$ and zero frequency of bad edges. No legal sequence has this mean. For periodic components even the cyclic phase has to be specified.

Present a shift of finite type by a finite one-step directed graph. If necessary take overlapping blocks of length $a$ as vertices, retaining the whole alphabet $\A^a$ for the auxiliary full shift. Read original symbols from the first letters of the blocks. An admissible prefix of $n$ blocks records $n+a-1$ original letters, so keep the \emph{original} metric base $\kappa$ in \eqref{eq:dimension}. For a strongly connected component $C$ containing a cycle, let $d$ be its period and number its cyclic classes modulo $d$ so that an edge advances the class by one. For a phase $\alpha\in\Z/d\Z$ add zero targets for the following discrepancies.
\begin{itemize}
 \item Use the indicator that successive vertices do not give an edge within $C$.
 \item For each $r=1,\ldots,d$ use the indicator that the vertex at $di-d+r$ does not lie in class $\alpha+r$ of $C$.
\end{itemize}
A vertex outside $C$ fails the class test. Denote by $K_{C,\alpha}$ the set of $(u,h)$ in the joint limit with these additional coordinates fixed at zero.

\begin{theorem}[Finite type]\label{th:sft}
For any one-sided shift of finite type, $E_X(u)$ is nonempty if and only if some $K_{C,\alpha}$ contains $(u,0)$. In that case
\[
         \HH E_X(u)=\frac{1}{\log\kappa}
           \max_{C,\alpha}\max\{h:(u,h)\in K_{C,\alpha}\},
\]
omitting empty fibers.
\end{theorem}
\begin{proof}
Fix $C,\alpha$. In a finite strongly connected graph, paths between two vertices exist at every sufficiently large length of the correct residue modulo $d$. Indeed the $d$-step graphs on the cyclic classes are primitive. Take a common threshold $D$. Mark sites in wrong classes and endpoints of bad edges, then mark all their neighbors within distance $D$ in the integer line. The marks have density zero for every word realizing the zero targets. There are infinitely many unmarked sites. Each internal marked interval has correctly phased flanks separated by at least $D$ edges. Fill the interval using the first compatible path in a fixed order, and fill a marked initial segment by backward extension. Unmarked adjacent pairs are already legal. This Borel repair and Lemma~\ref{le:repair} give the lower bound. The opposite bound for paths in a fixed phase is immediate.

Every infinite path eventually stays in a strongly connected component containing a cycle, because the component graph is finite and acyclic. Replace its finite beginning by a backward extension of the tail in that component. The test limits are unchanged. On each of countably many fixed prefix substitutions this operation preserves distances between sequences with the same prefix. Taking a countable union proves the upper bound for the whole graph.
\end{proof}

Continuous functions of finitely many tails on a closed admissible symbolic space can be extended continuously to the full product before forming the tests. The resulting characterization on the admissible space is independent of the extension. The two repairs just proved have different hypotheses. Intersecting unrelated constraints would require a repair respecting them together.

\subsection{Greedy expansions in every base \texorpdfstring{$\beta>1$}{beta greater than one}}
Let $T_\beta z=\beta z-\floor{\beta z}$ on $[0,1)$ and $x_i=\floor{\beta T_\beta^{i-1}z}$, with alphabet $\{0,\ldots,\lceil\beta\rceil-1\}$. Let $X_\beta$ be the set of these digit sequences and $\overline X_\beta$ its closure. Add the occurrence indicator of each finite word that is not a prefix of any greedy expansion, with target zero. Denote the feasible set at these zero targets by $K_\beta$.

\begin{theorem}[Greedy expansions]\label{th:beta}
The sets $E_{X_\beta}(u)$ and $E_{\overline X_\beta}(u)$ are nonempty exactly when $(u,0)\in K_\beta$. Write $h_*=\max\{h:(u,h)\in K_\beta\}$ in this case. Both symbolic dimensions in $d_\kappa$ equal $h_*/\log\kappa$. The Euclidean dimension of the set of $z\in[0,1)$ with the prescribed greedy averages equals $h_*/\log\beta$.
\end{theorem}
\begin{proof}
The extra tests vanish on the closure because shifted greedy sequences are greedy. An $n$-digit cylinder projects to an interval of diameter at most $\beta^{-n}$ by the inverse branch formula. Thus all upper bounds follow from Theorem~\ref{th:main}, using $\kappa=\beta$ for the Euclidean projection.

For the converse take $\rho$ from Theorem~\ref{th:main} at height $h_*$. A word is legal if it occurs as a greedy prefix. For each $j$ the proportion of starts of illegal $j$-words tends to zero almost surely. Choose $N_j\ge j^3$, $N_{j+1}\ge2N_j$, so that with probability at least $1-2^{-j}$ every prefix of length $n\ge N_j$ contains at most $n/j^3$ such starts (counting by the start position). Divide $[N_j,N_{j+1})$ into consecutive blocks of length $j$ and one possible shorter remainder. Replace illegal blocks, remainders and the initial segment before $N_1$ by zeros. By Borel--Cantelli almost surely all large $j$ obey the chosen bounds. Through $n$ the full illegal blocks in stages $j\ge J$ then cost at most $n\sum_{j\ge J}j^{-2}$ changed sites. Earlier stages are finite and remainders cost $O((\log n)^2)$. A partially seen final block costs $o(n)$.

For each remaining legal block drop the last digit, reduce the last positive digit of the remaining prefix by one if there is such a digit, and append a zero. This costs at most two changes per block, hence has density zero. Thompson \cite[\S5.1]{Tho} describes the Pfister--Sullivan strategy of setting the last nonzero digit to zero. For the effect of a decrement and the concatenation of full words see Li and Li \cite[Lemma 2.7, Propositions 3.1--3.2]{Li} and the references there. We check the endpoint needed for infinite concatenations. Starting with any tail value $y\in[0,1]$, invert the digits in reverse order by $z\mapsto(a+z)/\beta$. Trailing zeros, including the appended zero, bring the residual strictly below one. At the reduced digit the new residual is strictly smaller than the residual at that digit in an original legal expansion, since the incoming value is less than one. This strict inequality persists at every earlier step. All-zero blocks work directly. Thus all reverse residuals inside the block lie in $[0,1)$ even for terminal value one.

Finite concatenations with zero tails are therefore greedy. In the infinite concatenation every suffix has digit sum in $[0,1]$ by taking limits of these finite concatenations. Apply the reverse calculation in each block. Every suffix starting inside that block has value strictly below one. This includes each block boundary by using the following block. Consecutive suffix values therefore satisfy the greedy digit rule everywhere. Moreover every prefix ending at a block boundary is full. All tails in $[0,1)$ are allowed, and its interval has length $\beta^{-n}$ at length $n$. The schedule is deterministic and the changes Borel. Lemma~\ref{le:repair} gives the symbolic lower bound.

At each boundary length $n$ the distinct full intervals have disjoint interiors. Any interval of length at most $\beta^{-n}$ meets at most three. Consecutive boundary lengths $n,n'$ have $n'/n\to1$. For an interval of length between $\beta^{-n'}$ and $\beta^{-n}$ apply \eqref{eq:cost} at $n$ and sum over these three intervals. Mass distribution followed by $\eps\downarrow0$ proves the Euclidean lower bound.
\end{proof}

The symbolic repair has a shadowing interpretation. The shift on $\overline X_\beta$ is onto (prepend a zero) and has almost specification \cite[\S5.1]{Tho}. For $x$ satisfying the zero targets, choose $y_i\in\overline X_\beta$ nearest to $\sigma^i x$. For every fixed word length the two prefixes agree outside a set of indices of density zero. Thus $d_\kappa(y_i,\sigma^i x)$ has mean zero, and so does $d_\kappa(\sigma y_i,y_{i+1})$ since $\sigma$ is Lipschitz. By \cite[Theorem 3.5]{KKO} some orbit in the closure shadows $(y_i)$ in mean. Its initial sequence therefore differs from $x$ on a set of density zero. The block construction above also ensures strict greedy admissibility and supplies the full intervals needed for the Euclidean estimate.

In particular continuous tests of a finite list of sampled interval values are allowed if the function is continuous on the closed cube. The digit sum $\sum_{i\ge1}x_i\beta^{-i}$ is continuous on the closure and may be clamped to $[0,1]$ on the auxiliary full shift. Continuity only on the half-open interval need not give uniform cylinder approximation.

\section{Nonlinear expanding interval systems}\label{s:geometry}
Consider $m$ inverse branches $f_a:[0,1]\to[0,1]$ of class $C^1$ with disjoint image interiors and
\[
             0<c\le |f_a'|\le b<1 .
\]
Allow either orientation. Code by $\pi(x)=\lim_n f_{x_1}\circ\cdots\circ f_{x_n}(0)$, using all words or restricting to a one-sided shift of finite type $X$. In the linear two-branch case Liao and Rams \cite[Theorem 1.3]{LR} computed a binary pair spectrum. Fan, Liao and Wu \cite[Theorem 1]{FLW} treated locally constant observations for linear cookie cutters with several branches. Here the geometric contribution can depend on the entire future. Introduce the additional test
\begin{equation}\label{eq:lambda}
  \lambda_i(x)=\lambda(\sigma^{i-1}x),\qquad
  \lambda(x)=-\log |f_{x_1}'(\pi(\sigma x))| .
\end{equation}
It is continuous and bounded between $-\log b$ and $-\log c$. In a block presentation evaluate it on the original first letters. Use $K_X(F,\lambda)$ for $K(F,\lambda)$ on the full shift or the union of the separate $K_{C,\alpha}(F,\lambda)$ from Theorem~\ref{th:sft}.

\begin{theorem}[Coded interval spectrum]\label{th:geo}
For $E_X(u)\ne\varnothing$ the Euclidean dimension is
\begin{equation}\label{eq:ratio}
       \HH\pi(E_X(u))=\max\{h/v:(u,v,h)\in K_X(F,\lambda)\}.
\end{equation}
The defining conditions of $E_X(u)$ place no convergence requirement on the averages of $\lambda_i$.
\end{theorem}
\begin{proof}
For a word $w$ let $I_w=f_w([0,1])$, using composition in word order. Let $\omega$ be a common modulus of continuity of the log absolute derivatives. On a word of length $n$, the log derivatives of the composition at two arguments differ by at most
\[
       D_n=\sum_{j=0}^{n-1}\omega(b^j)=o(n),
\]
by contraction of each suffix and the chain rule. In particular for every continuation $x$ of $w$ the mean value theorem gives
\begin{equation}\label{eq:length}
   \left|\log|I_w|+\sum_{i\le n}\lambda_i(x)\right|\le D_n .
\end{equation}
As in Theorem~\ref{th:sft} it suffices to work in one component and phase at a time. A fixed prefix substitution acts on coded tails by a bi-Lipschitz map, since each of the two finite compositions has derivative bounded above and away from zero. A finite union of compact feasible sets and the lower bound on $v$ ensure attainment in \eqref{eq:ratio}.

For $0<s<\HH\pi(E_X(u))$ in the chosen phase, lift an exponent-$s$ Frostman measure from a compact subset of the image to the codes. The image of the Borel set is analytic. Off the countable set of all cylinder endpoints the inverse code is unique and Borel by the nested interval tests. Those endpoints have zero mass. For the lifted law $\nu$, a prefix has mass at most a constant times $|I_w|^s$, hence
\[
       H_\nu(X_1,\ldots,X_n)\ge
             s\sum_{i\le n}\E_\nu\lambda_i-sD_n-O(1).
\]
A prefix of $n$ overlapping blocks specifies at least the first $n$ digits, so the same lower bound applies in that presentation. Use \eqref{eq:parts} and $D_N/N+\sum_{i<N}D_i/(i(i+1))=o(L_N)$. Along a subsequence the harmonic expected expansion converges to some $v$, while every finite collection of harmonic expected scores converges to its targets. This gives $(u,v,sv)\in K_X(F,\lambda)$. At dimension zero a point mass and a subsequence for $v$ give feasibility.

For the lower bound take a feasible triple. Realize all the ordinary averages, including $v$, by Theorem~\ref{th:main}, using the repair of Theorem~\ref{th:sft} if needed. Apply Lemma~\ref{le:repair}, also restricting to a positive-mass set where the expansion averages of the output are within $\eps$ of $v$ at all large lengths. The mass estimate \eqref{eq:cost} holds for original digit prefixes as well, up to a fixed length shift in a block presentation.

Stop each sequence at the first $w$ with $|I_w|\le r$. Its length $n$ is comparable to $\log(1/r)$ uniformly, since $c^n\le|I_w|\le b^n$ and the parent length exceeds $r$. The ratio of the minimum and maximum absolute derivatives of the parent is at least $e^{-D_{n-1}}$. Thus
\[
                 |I_w|\ge cr e^{-D_{n-1}}.
\]
Distinct stopping intervals have disjoint interiors. An interval of length $2r$ therefore meets at most $\exp(o(\log(1/r)))$ of them, by summing lengths inside an interval of length $4r$. Each contributing word satisfies $n\ge \log(1/r)/(v+\eps+o(1))$ by \eqref{eq:length}. Sum \eqref{eq:cost} and let $\eps\downarrow0$ to obtain the exponent $h/v$.
\end{proof}

The theorem concerns the coded image. On uniquely coded orbits one can in particular test continuous functions of sampled iterates. A choice between codes at touching endpoints has no effect on a positive dimension, but can affect existence at dimension zero. Disjoint compact branch images remove this ambiguity.

\section{When do prefix counts give the dimension?}\label{s:gap}
We now study exact constraints without average targets, in the metric $d_m$. Prefix counts weight every admissible word equally. Extending the words and then forgetting the new symbols may produce different weights. We quantify this discrepancy at two lengths. For the independent multiplicative layers of \cite[Theorem 2.2(ii)]{PSSS} equality of Hausdorff and Minkowski dimensions is characterized by equal numbers of continuations at each level of the component tree. The following criterion permits interactions between layers and uses no arithmetic assumption.

Let $X\subset\Sigma$ be nonempty and closed. Assume that replacing any one digit of any element of $X$ by a distinguished symbol $0$ preserves $X$. A finite assignment is \emph{extendible} if it occurs on its specified sites in some element of $X$. A \emph{minimal forbidden pattern} is a nonextendible assignment all of whose proper restrictions are extendible. We count labeled assignments, each once. Assume that every minimal pattern has at most $k$ sites and that every site belongs to at most $D$ such patterns, where $k,D\ge1$.

Let $A(n)$ be the number of extendible $n$-prefixes and $B(n,N)$ the number of minimal forbidden patterns contained in $[1,N]$ and meeting both $[1,n]$ and $[n+1,N]$. For any probability $\nu$ on $X$ write
\[
      \Delta_n(\nu)=\log A(n)-H_\nu(X_1,\ldots,X_n).
\]
In particular $\HB X$ and $\LB X$ are the upper and lower limits of $\log A(n)/(n\log m)$, since closed balls of radius $m^{-n}$ are exactly cylinders.

\begin{theorem}[Crossings and entropy loss]\label{th:gap}
There is $c_0=c_0(m,k,D)>0$ such that for every probability $\nu$ on $X$ and $1\le n<N$,
\begin{equation}\label{eq:delta}
                 \Delta_n(\nu)+\Delta_N(\nu)\ge c_0 B(n,N).
\end{equation}
Moreover $\HH X=\HB X$ if and only if $\log A(n)/n$ converges and $B(n,2n)=o(n)$. Equivalently, the latter estimate may be imposed at $N=\floor{Ln}$ for any one fixed $L>1$, or for every fixed $L>1$.
\end{theorem}

\subsection{The entropy inequality}
An extendible assignment can be completed by zeros by successive replacements and closedness. Thus no minimal forbidden pattern specifies a zero, and a finite word is extendible exactly when it contains no such pattern. Let $U_n,U_N$ be the uniform laws on the extendible prefixes. The deficits $\Delta_n,\Delta_N$ are the relative entropies of the corresponding prefix laws of $\nu$ with respect to these uniforms.

Join sites belonging to a common minimal pattern by an edge. The degree is at most $d=D(k-1)$. Greedily choose crossing patterns $e$ with the distance between distinct chosen supports greater than two. Each choice excludes at most $k(1+d+d^2)D$ patterns including itself. At least $B(n,N)/(k(1+d+d^2)D)$ are chosen. Let $S_e$ be the support of $e$ together with all its neighbors. These sets are disjoint and have cardinality at most $K_0=k(1+d)$.

Read the patches $S_e\cap[1,n]$ successively, in a common order for all three laws. Fix any preceding patch history of positive $\nu$-probability. It has positive probability under both uniform laws. Compare the following two assignments on the next patch.
\begin{itemize}
 \item $A$ puts zeros throughout the patch,
 \item $B$ puts the prescribed symbols of $e$ at its sites up to $n$, and zeros elsewhere in the patch.
\end{itemize}
Write $P_n,P_N$ for the conditional laws of this prefix patch under $U_n,U_N$. We claim that
\[
             P_n(A)=P_n(B),\qquad P_N(A)-P_N(B)\ge m^{-K_0}.
\]
At length $n$ substitute $B$ into any completion of $A$. A newly violated minimal pattern would contain a newly written nonzero, so its entire support would lie in the patch. Since its symbols are nonzero, it would be a restriction of the prefix part of $e$, itself a proper extendible restriction. Resetting to $A$ gives the inverse bijection.

At length $N$ resetting $B$ to $A$ is still injective. To count what it misses, start with \emph{every} admissible length-$N$ word with the given history. Clear $S_e\cap[1,N]$ to zero except for the sites of $e$ after $n$, where we write their prescribed symbols. Disjointness preserves the history. Any new violation would contain a newly written nonzero and hence lie in $S_e$, making it a restriction of the proper suffix part of $e$. Thus the output is admissible and has patch $A$. Restoring $B$ would complete $e$, so the output lies outside the injection's image. At most $m^{K_0}$ inputs give any one output, proving the claim.

Write $R$ for the conditional patch law of $\nu$. Testing with $\ind_A-\ind_B$ gives $\TV(P_n,P_N)\ge m^{-K_0}/2$, where total variation is half the $\ell^1$ distance. By Pinsker's inequality in nats and the triangle inequality,
\[
  D_{\rm KL}(R\Vert P_n)+D_{\rm KL}(R\Vert P_N)
  \ \ge\ 2\TV(R,P_n)^2+2\TV(R,P_N)^2\ \ge\ \TV(P_n,P_N)^2
  \ \ge\ m^{-2K_0}/4 .
\]
Average over histories under $\nu$ and sum over the patches. The relative entropy chain rule gives the divergences on the vectors of patches. Data processing bounds them by the two full prefix divergences, proving \eqref{eq:delta} with
\begin{equation}\label{eq:constant}
              c_0=\frac{m^{-2K_0}}{4k(1+d+d^2)D}.
\end{equation}

\subsection{Necessity and sufficiency}
Equality $\HH X=\HB X$ forces convergence of $\log A(n)/n$ since $\HH X\le\LB X$. Whenever this limit $a$ exists, suppose $B(n,\floor{Ln})\ge\delta n$ infinitely often. For $0<s<\HH X$ a Frostman law has entropy at least $sj\log m-O(1)$ at length $j$. Divide \eqref{eq:delta} by $n$ along this subsequence to get $c_0\delta\le (1+L)(a-s\log m)$. Letting $s\uparrow\HH X$ gives
\begin{equation}\label{eq:quantgap}
           \HH X\le\frac{a-c_0\delta/(1+L)}{\log m}.
\end{equation}
When $\HH X=0$, a point mass in \eqref{eq:delta} gives nonnegativity of the right hand side. Thus equality requires sparse crossing. For the equivalence of factors, iterate $n_0=n$, $n_{j+1}=\floor{Ln_j}$ until reaching any fixed multiple $Mn$. For large $n$ this takes boundedly many steps, all $n_j=O_M(n)$ with $L$ fixed. Charge each crossing to the step containing its largest site. Its first site is at most $n$, so $B(n,\floor{Mn})\le\sum_j B(n_j,n_{j+1})=o(n)$ if the estimate holds for $L$.

Conversely take consecutive blocks with endpoints $n_j=\floor{(1+\eta)^j}$, $0<\eta<1$, omitting repetitions and starting at site one. In block $j+1$ mark the last site of every minimal pattern whose last site is in this block and whose first lies in a previous block. There are at most $B(n_j,n_{j+1})=o(n_j)$ marks. The cumulative number $b_j$ through $n_j$ is $o(n_j)$ by geometric growth.

On each block choose independently a uniform word avoiding all internal minimal patterns, then reset the marks to zero. Every pattern crossing blocks loses its last prescribed nonzero digit. Every internal pattern is still avoided. All finite prefixes are therefore extendible and the output belongs to $X$ by closedness. At $n_j$ the product of the internal counts is at least $A(n_j)$ by restriction. The output probability of a prefix is thus at most $m^{b_j}/A(n_j)$. Between successive endpoints the cylinder masses only decrease. This yields dimension at least $a/((1+\eta)\log m)$ by mass distribution. Let $\eta\downarrow0$ to finish the proof of Theorem~\ref{th:gap}.

\paragraph{Why the hypotheses enter.}
In the binary system $x_1x_j=0$ for $j\ge2$ the degree bound fails. There are $n$ crossings at $2n$ but the tail with $x_1=0$ has full dimension. For the equality constraints $x_i=x_{2i}$ at odd $i$, individual replacement fails. The pairs are disjoint, and independent fair bits on pairs and remaining sites give uniform prefixes at every length. The number of free bits is $3n/4+O(1)$, even though there are linearly many crossings. Finally, alternating successively dominant blocks of forced zeros and free sites has no crossings and count rates with lower limit zero and upper limit $\log m$. Its Hausdorff dimension is zero.

\section{A diameter criterion for rounded affine rules}\label{s:arithmetic}
Take a finite family of relations as in Corollary~\ref{co:safe}, each closed under replacing \emph{any individual} entry by zero. This hypothesis is stronger than \eqref{eq:blw}. For instance $c\le a$ on binary triples $(a,b,c)$ satisfies \eqref{eq:blw} for $*=0$, but setting $a=0$ alone need not preserve the inequality. Use the diameter of a pattern's support in the ordinary integer line.

\begin{theorem}\label{th:diam}
For these rounded affine rules the box dimension of $X$ exists, and
\begin{equation}\label{eq:diam}
        \HH X=\BB X
       \quad\Longleftrightarrow\quad
       \sup_e\diam(\operatorname{supp}e)<\infty
\end{equation}
over all minimal forbidden patterns $e$, with the empty family considered bounded. For integer slopes and given integer parts of the offsets, equality can be decided by finitely many comparisons.
\end{theorem}
\begin{proof}
Collapse coincident slots to physical sites, requiring consistent labels, before deleting zero entries from a forbidden assignment on a row. The resulting pattern is still forbidden, since a legal extension would give the forbidden tuple by resetting the other sites. Conversely, a nonextendible assignment has a zero completion violating some row. The resulting nonzero pattern on that row is a forbidden subassignment. Thus the minimal patterns are exactly the inclusion-minimal labeled assignments obtained this way, counted without duplicates. The arity and degree bounds follow from the finite lists, the finite alphabet and the bounded number of inverse images per slot.

\smallskip\noindent\emph{Existence of the count rate.}
Use Lemma~\ref{le:split} for the union of the lists and the identity, retaining the constraints only on the good rows. The relaxed set is a product of finite sets of legal piece words. For each type write $S_{\tau,j}$ for the extendible prefixes of length $j$ within that finite set, and put $1/a_{\tau,k_\tau+1}=0$. The limiting log count per site of the relaxed set equals
\begin{equation}\label{eq:count}
       \sum_\tau d_\tau\sum_{j=1}^{k_\tau}
        \left(\frac1{a_{\tau j}}-\frac1{a_{\tau,j+1}}\right)\log|S_{\tau,j}|.
\end{equation}
Indeed the number of roots contributing exactly $j$ visible sites is $n$ times the corresponding weight including $d_\tau$, plus $o(n)$, by subtracting the two visibility counts. Equal leading coefficients give zero weight at that intermediate length. Counts multiply over pieces.

A discarded row touching $[1,n]$ has base at most $Cn+O(1)$, with $C$ depending only on the lists. Reset every prefix site of every such discarded row to zero, and complete by zeros after $n$. All discarded constraints now see zeros, and the retained ones are obtained by individual replacements in a relaxed extension. The set of prefix sites reset is deterministic, of size $O(\delta n)+o(n)$ with implicit leading constant independent of the partition. Thus the logarithmic multiplicity of this operation is also $O(\delta n)+o(n)$. The upper and lower count rates coincide by taking $\delta\downarrow0$.

\smallskip\noindent\emph{Detection of long patterns.}
Fix a list and a choice of occupied slots and labels, taking all occurrences of each occupied physical site. Whether these data at base $i$ produce a minimal pattern is a finite floor test. Indeed, check the zero completion for the pattern and for each single-site deletion. Only rows incident to an occupied site need to be inspected, since the all-zero tuple is legal. The inverse-slot enumeration of Lemma~\ref{le:split} finds them. Lemma~\ref{le:freq} now says that each such choice occurs finitely often or with positive density.

Equal slopes among all occupied sites give a uniform diameter bound. If diameters are unbounded, some fixed choice has distinct extreme occupied slopes $u_0<v_0$ and positive density. For sufficiently small fixed $\eps>0$ consider bases in
\[
             \frac{(1+\eps)n}{v_0}<i<
             \frac{(1-\eps)n}{u_0}.
\]
By subtracting two prefix counts, linearly many of these bases give the specified pattern. For large $n$ they all cross the cut at $n$ and lie inside $[1,\floor{Ln}]$ for any fixed $L>v_0/u_0$. Multiplicity is bounded by the inverse-slot bound. Theorem~\ref{th:gap} gives a strict gap. Conversely a uniform diameter bound and bounded degree leave $O(1)$ crossings at any cut, so the two dimensions agree.

For integer slopes the offsets may first be replaced by their floors. All the incidence and minimality tests are then rational affine tests with floors. Clearing denominators and splitting into finitely many residue classes makes the comparisons eventually constant on each class, with computable thresholds. It suffices to check whether a mixed choice survives on one of these classes. No effective representation of arbitrary real inputs is asserted.
\end{proof}

\begin{example}[A local and a multiplicative exclusion]\label{ex:coupled}
Consider on two symbols
\begin{equation}\label{eq:coupled}
             x_i x_{i+1}=0,\qquad x_i x_{2i} x_{3i}=0
                      \qquad(i\ge1).
\end{equation}
This is the golden-mean case of the coupled system in \cite[(1.41), \S4]{BHL}. Each triple of ones at $i,2i,3i$ for $i\ge2$ is minimal, since every pair is nonadjacent and extends by zeros. Thus $\HH X<\BB X$. In fact the bases $n/2<i\le n$ already give at least $n/2$ crossings through $3n$ for $n\ge4$. Figure~\ref{fig:bias} exhibits the prefix bias at one such crossing. Replacing the triple by $x_i x_{i+1}x_{3i}=0$ makes the entire second family redundant. The remaining minimal patterns are adjacent pairs, so the dimensions agree despite the long distances appearing in the displayed rules.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.70cm,y=.70cm,font=\small,line join=round,line cap=round]
\fill[deep!6,rounded corners=2pt] (.54,1.65) rectangle (4.46,3.55);
\draw[deep!65,dashed] (4.5,-.48)--(4.5,4.37);
\foreach \j in {1,...,12}{\node[text=deep] at (\j,4.13) {$\j$};}
\node[anchor=east,text=deep,font=\small\bfseries] at (.35,4.13) {Site};
\node[anchor=east] at (.35,3.05) {First prefix};
\node[anchor=east] at (.35,2.1) {Second prefix};
\node[anchor=east,text=brick] at (.35,.1) {Excluded};
\foreach \j in {1,...,4}{\node at (\j,3.05) {$0$};}
\foreach \j in {1,2,4}{\node at (\j,2.1) {$0$};}
\node[text=brick] at (3,2.1) {$\mathbf 1$};
\foreach \j in {5,...,12}{
 \foreach \k in {2.1,3.05}{\fill[deep!55] (\j,\k) circle (1.05pt);}
}
\draw[deep!40] (12.8,1.6)--(12.8,4.48);
\node[text=deep,font=\small\bfseries] at (14.3,4.13) {Local};
\node[text=deep,font=\small\bfseries] at (16.55,4.13) {Both};
\node at (14.3,3.05) {$55$};
\node at (14.3,2.1) {$55$};
\node at (16.55,3.05) {$55$};
\node[text=brick] at (16.55,2.1) {$52$};
\draw[brick,line width=.9pt] (3,.5)--(3,1.05)--(9,1.05)--(9,.5) (6,.5)--(6,1.05);
\foreach \j in {3,6,9}{
  \node[circle,draw=brick,fill=brick!11,text=brick,minimum size=13pt,inner sep=.5pt] at (\j,.1) {$\mathbf 1$};
}
\foreach \j in {1,2,4,5,7,8,10}{\node at (\j,.1) {$0$};}
\node[rounded corners=2pt,draw=deep!50,fill=deep!5,minimum width=1.26cm,inner sep=2pt] at (11.5,.1) {$a\quad b$};
\node at (15.3,.1) {$\overline{ab}\in\{00,01,10\}$};
\end{tikzpicture}
\caption{The two four-digit prefixes end in zero. Each has 55 continuations to length 12 under adjacency alone. In \eqref{eq:coupled} only the second prefix loses any of these continuations. The three highlighted sites must then all be one to cause a violation. Positions 5, 7, 8 and 10 must be zero by adjacency, leaving exactly three choices for positions 11 and 12. The proof of \eqref{eq:delta} accumulates such biases on disjoint neighborhoods.}
\label{fig:bias}
\end{figure}

\appendix
\section{Finite precision for integer-affine rules}\label{s:periodic}
For the exact dimensions in Example~\ref{ex:coupled}, and more generally for the common replacement rules of Corollary~\ref{co:safe} with integer slopes, there is a useful alternative to approximating a zero fiber of $K(F)$. We give finite upper and lower bounds for the dimensions of the entire constrained set. Integer offsets suffice after taking floors. We keep the metric $d_m$.

\begin{proposition}\label{pr:periodic}
For each $\eps>0$ there is a periodic set $W\subset\N$ of density below $\eps$ such that fixing its coordinates to $*$ leaves a subsystem $Y\subset X$ with independent finite components of uniformly bounded size. Both box dimensions exist and
\[
 0\le\HH X-\HH Y\le\operatorname{dens}W,\qquad
 0\le\BB X-\BB Y\le\operatorname{dens}W .
\]
Finite formulas for the two dimensions of $Y$ are given in \eqref{eq:per}.
\end{proposition}
\begin{proof}
Use the primes in the integer slopes as generators in Lemma~\ref{le:split}, so $a_c$ are positive integers for $c\in B$. We first make the cut periodic. Define a step function $C(x)$ on the circle by the same reversed minimum rule using the bins of $\fr{a_c x}$. For uniform $x$ each nonzero integer difference $(a_c-a_e)x$ is uniform modulo one. As in the proof of \eqref{eq:labels}, choose $M,Q$ and a bin order making the measure of failure of $C(rx)=C(x)+v(r)$ for any slope as small as desired. Endpoints of the step function are rational.

Set $C_t=C(t/P)$ for a sufficiently large integer $P$. The failure density for unshifted slopes tends to the circle measure by Riemann sums. A fixed offset $b$ changes $C(ri/P)$ to $C((ri+b)/P)$ only when the former argument lies within $|b|/P$ of a step endpoint, a further density tending to zero. Thus the bad bases form a periodic set of arbitrarily small density, testing the coloring also at nonpositive integers. Delete all images of its residue classes in all slots. For $ri+b$ a single class modulo $P$ costs at most one class modulo $rP$. Deleting every slot ensures that even an edge between two surviving nonbase sites cannot come from a bad row.

On a good row the normalized positions $y_t=t/a_{C_t}$ differ from $i/a_{C_i}$ by at most $\max |b|$. Choose an integer strip width $D>2\max |b|$ and a large integer period $T>D$. Delete all sites with $y_t$ in a strip of width $D$ modulo $T$ with a common phase. Membership is periodic in $t$ with a period divisible by $P$ and all $Ta_c$. Averaging the phase gives additional density at most $D/T$ for some phase. No surviving edge of a row clique can cross a strip. As before, the complementary intervals contain uniformly boundedly many sites. Call the resulting deleted set $W_0$.

If \eqref{eq:blw} is used, take
\[
         W=\bigcup_{j=0}^{H-1}2^j W_0\ \cup\ 2^H\N .
\]
It is periodic, closed under doubling, and of density at most $2\operatorname{dens}W_0+2^{-H}$. Otherwise use $W=W_0$. The choices give $\operatorname{dens}W<\eps$. Substituting stars on $W$ preserves every legal word by the replacement hypotheses. Retain all residual constraints, including unary ones. Each belongs to a single surviving component, unless it is already all stars. Consequently $Y$ is a product over the components, with the other sites fixed.

By exploring incident rows as in Lemma~\ref{le:split}, the ordered positions of a component rooted at $t$ are rational affine functions $a_{\tau j}t+b_{\tau j}$ on each type, refined by congruence tests. The root sets are eventually periodic because inverse slots use divisibility, $W$ is periodic and affine comparisons stabilize on residue classes. Write $d_\tau$ for the root density, $S_\tau$ for the set of allowed full component words and $S_{\tau,j}$ for its prefixes. Ignore finitely many exceptions. Put $w_{\tau j}=1/a_{\tau j}-1/a_{\tau,j+1}$ with the last subtracted reciprocal zero. Then
\begin{equation}\label{eq:per}
 \begin{split}
 (\log m)\BB Y&=\sum_\tau d_\tau\sum_j w_{\tau j}\log|S_{\tau,j}|,\\
 (\log m)\HH Y&=\sum_\tau d_\tau\max_{\mu\text{ on }S_\tau}
                                \sum_j w_{\tau j}H_\mu(Z_1,\ldots,Z_j).
 \end{split}
\end{equation}
The first formula is the visibility count \eqref{eq:count}. In the second, the inner sum equals $\sum_j H_\mu(Z_j\mid Z_{<j})/a_{\tau j}$ by the chain rule. For an upper bound use a Frostman law on $Y$, apply \eqref{eq:parts}, and replace it by the product of its component marginals. Fixed sites contribute zero. The averaging argument of \eqref{eq:replacement} now bounds the harmonic entropy by the right side of \eqref{eq:per} up to $o(1)$, since every averaged law is supported on $S_\tau$. For the lower bound sample independent maximizing component words. Expected prefix information per site tends to the displayed sum by counting visible prefixes. The realized information is a sum of independent bounded variables with uniform bounds because the finite list of chosen laws has only finitely many positive prefix probabilities. Its variance is $O(n)$. The square-subsequence argument of Section~\ref{s:realize} gives the lower bound.

Finally every cylinder of $Y$ of length $n$ lifts under replacement to at most $m^{|W\cap[1,n]|}$ cylinders of $X$ at that same length. Apply this to counts and to arbitrary fine cylinder covers. If $s>\HH Y$, a cover with small sum of $s$-powers of diameters lifts to one with small sum at exponent $s+\operatorname{dens}W+\delta$ for any $\delta>0$, using cylinder scales $m^{-n}$. This proves the Hausdorff bound. The lower and upper box dimensions of $X$ are squeezed between $\BB Y$ and $\BB Y+\operatorname{dens}W$, hence coincide by arbitrarily small loss.
\end{proof}

Finite searches over permutations, periods and strip phases suffice. On each finite simplex use a mesh and the modulus of continuity of $-x\log x$. Periods and components may be large.

\section{The successor and doubling rule}\label{s:tree}
Let $X_R$ be defined by a single nonempty relation $R\subset\A^3$ on $(i,i+1,2i)$ satisfying \eqref{eq:blw}. Write $X_R^{[L]}$ for the subset with $x_{Lk}=*$ for all $k\ge1$. Ban, Lai and Wu \cite[Corollary 2.4]{BLW} evaluate its dimension for even $L$ assuming a positive eigenpair and a primitive average transition matrix. We prove existence of the eigenpair and obtain the formula even when primitivity fails.

We recall the block model of \cite[(7)--(11)]{BLW}. Let $P_R,Q_R$ be the projections of $R$ onto its first two coordinates and its third coordinate, respectively. For even $L\ge2$, write $u=(u_0,\ldots,u_{L-1})$, with the convention $u_L=*$. The alphabet $E_L$ consists of the words satisfying
\[
 u_0=*,\qquad (u_s,u_{s+1})\in P_R\quad(0\le s<L),\qquad
 u_t\in Q_R\quad(0\le t<L,\ t\text{ even}).
\]
The block starting at $Lk$ has children starting at $L(2k+i)$, $i=0,1$. For $u,v\in E_L$ set
\[
 A_i(u,v)=1\quad\Longleftrightarrow\quad
 (u_s,u_{s+1},v_{2s-iL})\in R
 \quad\text{for all }s\text{ with }iL\le 2s<(i+1)L,
\]
and put $A_i(u,v)=0$ otherwise. The tree consists of label sequences $Y$ with $A_i(Y_k,Y_{2k+i})=1$, in the metric $e^{-\ell}$ for common prefix length in this order. For $z>0$ and $w\in\R^{E_L}$ define
\[
 G_L(z)_u=\sqrt{(A_0z)_u(A_1z)_u},\qquad
 f(w)_u=\log G_L(e^w)_u
       =\tfrac12\sum_{i=0}^1\log\sum_{v:A_i(u,v)=1}e^{w_v}.
\]

\begin{proposition}\label{pr:tree}
There is a positive eigenpair $G_L(z)=\lambda_L z$ on all of $E_L$. Every root cylinder of the tree has Hausdorff dimension $\log\lambda_L$. In particular
\[
 \HH X_R^{[L]}=\frac{\log\lambda_L}{L\log m},
 \qquad 0\le\HH X_R-\HH X_R^{[L]}\le\frac1L,
 \qquad \HH X_R^{[2^j]}\nearrow\HH X_R .
\]
For $w^{(n)}=f^n(0)$, the interval
\[
 \left[\frac{\min_u w^{(n)}_u}{nL\log m},\
       \frac{\max_u w^{(n)}_u}{nL\log m}+\frac1L\right]
\]
contains $\HH X_R$ and has width at most $(1-2/L)/n+1/L$ in exact arithmetic.
\end{proposition}
\begin{proof}
\emph{A positive eigenvector.}
By \eqref{eq:blw} the projections $P_R$ and $Q_R$ allow individual replacement by $*$. Hence so does $E_L$. Also $o=*^L$ is an allowed child of every parent in both directions, since $(a,b,*)\in R$ for each $(a,b)\in P_R$. In particular $f$ is finite everywhere.

Write $u'\preceq u$ if $u'$ is obtained from $u$ by replacing some entries by $*$, and let $d_H$ denote Hamming distance. Suppose that for some $K\ge0$
\begin{equation}\label{eq:hamming}
       w_u-w_{u'}\le K d_H(u,u')\qquad(u'\preceq u).
\end{equation}
Let $D_i$ be the set of changed indices $s$ in half $i$ of $u$. In each allowed child $v$ in direction $i$, replace $v_{2s-iL}$ by $*$ for $s\in D_i$. The resulting $v'$ is allowed from $u'$. Indeed a change in a first entry is accompanied by replacement of the third, and a second entry can be replaced independently. The map has multiplicity at most $m^{|D_i|}$ and $w_v-w_{v'}\le K|D_i|$. Comparing the two sums in $f$ gives
\[
      f(w)_u-f(w)_{u'}\le \tfrac12(K+\log m)d_H(u,u').
\]
Each changed first entry contributes to just one direction. Thus \eqref{eq:hamming} is preserved for $K=\log m$.

For this $K$ we also have
\begin{equation}\label{eq:span}
       \max f(w)-\min f(w)\le (L-2)\log m .
\end{equation}
Indeed reset the $r=L/2-1$ positive even indices of a child to $*$. The resulting set of words is exactly the set in $E_L$ with all even entries equal to $*$, independently of parent and direction. All these words are allowed from every parent and are fixed by the reset. If $S$ is the sum of $e^{w_v}$ over them, each child sum lies between $S$ and $m^{2r}S$, by multiplicity $m^r$ and \eqref{eq:hamming}. This proves \eqref{eq:span}.

The map $w\mapsto f(w)-f(w)_o\mathbf 1$ preserves the compact convex set given by \eqref{eq:hamming} with $K=\log m$, $w_o=0$ and $\norm w\le(L-2)\log m$. It contains zero. Brouwer's theorem gives a fixed point $w$, whence $z=e^w$ and $\lambda_L=\exp(f(w)_o)$. Monotonicity and commutation with addition of constants give
\[
 \min w^{(n)}\le n\log\lambda_L\le\max w^{(n)}
\]
by applying $f^n$ to $\min w\,\mathbf 1\le w\le\max w\,\mathbf 1$ and evaluating at a minimum and a maximum of $w$. The width estimate follows from \eqref{eq:span} once the dimension formula is proved.

\smallskip\noindent\emph{Dimension at each root.}
The eigenpair gives the variational identity of \cite[Lemma 4.2]{BLW}. To obtain the dimension without primitivity, fix any root and sample each subsequent label, given all earlier labels, with transition probabilities
\[
       P_i(u,v)=\frac{A_i(u,v)z_v}{(A_i z)_u},
       \qquad Q=\tfrac12(P_0+P_1).
\]
Write $\mu$ for this law. Following \cite[Lemmas 4.4--4.5]{BLW}, let $\nu_n$ be the empirical distribution of the first $n$ labels and $q=\floor{(n-1)/2}$. Then almost surely
\[
                       \nu_n-\nu_q Q\longrightarrow0 .
\]
Indeed subtract the conditional mean from each nonroot state indicator. Bounded martingale differences sum to $o(n)$ almost surely by the exponential martingale bound. Grouping the conditional means by the first $q$ parents gives $2q\nu_q Q$, with at most one child left over. Now $\alpha=\min_u Q(u,o)>0$. Subtracting $\alpha\delta_o$ from every row shows that $Q$ contracts $\ell^1$ distances between probability rows by a factor at most $1-\alpha$. For its unique stationary row $\pi$, the limsup of $\|\nu_n-\pi\|_1$ is thus at most $1-\alpha$ times itself, so $\nu_n\to\pi$.

For every allowed sequence with the fixed root, pair the two children of each of the first $q$ parents in the log likelihood. The eigenvector equation gives
\[
 -\log\mu[Y_1\ldots Y_n]
    = 2q\log\lambda_L+2\sum_{k=1}^q w_{Y_k}
                       -\sum_{j=2}^{2q+1}w_{Y_j}+O(1).
\]
The possible last transition has bounded cost since only allowed transitions occur. No logarithm of a stationary mass is needed. Dividing by $n$, the last two sums cancel in the limit $\mu$-almost surely by empirical convergence. This gives the lower bound by mass distribution.

For the upper bound, along $n=2^j-1$ the normalized difference of the sums is the difference of successive prefix averages of $w$ (earlier minus later), up to $o(1)$. Its lower limit is nonpositive on every sequence by boundedness. Thus for each $\eps>0$ every sequence has arbitrarily long prefixes of mass at least $e^{-n(\log\lambda_L+\eps)}$. Taking the first such prefix beyond any prescribed length gives a disjoint cylinder cover with sum of $(\log\lambda_L+\eps)$-powers of diameters at most one. This proves the upper bound.

Finally \cite[Theorem 2.2]{BLW} takes the maximum over roots compatible with the initial $L-1$ digits, divides by $L\log m$ and bounds the restriction loss by $1/L$. The all-star root is compatible, and the restricted sets are nested along powers of two.
\end{proof}

Primitivity can fail even at a dyadic length. On $\{0,1\}$ let $R$ impose $ab=0$ and $c\le a$. It satisfies \eqref{eq:blw} with $*=0$. At $L=8$ the word $00101000$ belongs to $E_8$, but its ones at indices $2,4$ would require consecutive ones in either parent half. Its column in $Q$ is zero.

\section*{Contributions}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}